\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal N}
\newcommand{\cl}{\operatorname{Cl}}
\date{}
\title[Tangential phases of arithmetic transport]{Tangential phases of matrix transport\\
at a dense set of rational singularities}
\hypersetup{pdftitle={Tangential phases of matrix transport at a dense set of rational singularities},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the fifteenth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
We study open-arc transport for a triangular differential system whose
coefficient is a Cauchy transform of noncommuting matrix masses at the
rationals. A uniform approximation by the flow of at most one mass gives
an exact criterion for the entire transport matrix to converge at an
irrational center. Two one-sided Diophantine limsups determine the
extremal phases of the last diagonal entry. We describe the matrix
cluster set even for infinite limsups. In every size $m\ge2$ it can
be the full diagonal unitary torus although the normalized masses
converge to a rank-one matrix. We prescribe the two
limsups independently in every real interval. For endpoint angles
$r^\kappa$ the realizing centers can all be chosen Liouville. For
angles $\exp(-\kappa r^{-\alpha})$ with $0<\alpha<s/2$, where
$s>2$ governs the decay with the denominator, the construction includes centers
of finite irrationality exponent. The sets of divergent transport
have Hausdorff dimensions zero and $2\alpha/s$, respectively.
\end{abstract}
\maketitle

\section{The phase law}

An isolated simple pole of a scalar logarithmic differential contributes
a multiple of the change in the logarithm along a path. When the poles
are dense on the real line, a short path in the upper half-plane can
pass very close to one of them. The change in argument stays bounded,
while the change in log modulus can be large. We determine the effect
on transport for a matrix system with rationally supported boundary
measure. In this system a scalar phase detects convergence of the full
matrix, even though different masses need not commute.

Write $\HH=\{z\in\C:\im z>0\}$ and fix $s>2$. We use a locally finite
matrix measure
\[
 \M=\sum_{t\in\Q}N_t\delta_t,\qquad
 \sum_{t\in\Q}\frac{\|N_t\|}{1+t^2}<\infty.
\]
Here and below local finiteness refers to total variation.
All matrices have the same finite size $m$, and the norm is the operator
norm. Our assumptions are as follows.
\begin{enumerate}
\item Each $N_t$ is real upper triangular and
admits a diagonalization $N_t=P_tD_tP_t^{-1}$ with
$\|P_t\|\,\|P_t^{-1}\|$ bounded locally uniformly in $t$.
\item Write $w_t=-(N_t)_{mm}>0$. On every bounded interval, for
$t=p/d$ in lowest terms with $d>0$ and every sufficiently small $\eta>0$,
\begin{equation}\label{bounds}
 d^{-s}\ll w_t,\qquad w_t\le\|N_t\|\ll w_t\ll_\eta d^{-s+\eta}.
\end{equation}
\end{enumerate}
The constants can depend on the interval and the system. Section~\ref{arith}
constructs such a system from the divisor function with $m=3$.
For a constant real upper triangular matrix $C$ set
\begin{equation}\label{system}
 \K(z)=C+\sum_{t\in\Q}N_t\left(\frac1{z-t}+\frac{t}{1+t^2}\right),
 \qquad \frac{\dd Y}{\dd z}=\frac{\K(z)}{2\pi\ii}Y .
\end{equation}
The compensation gives normal convergence on compact subsets of $\HH$.
The frame in \eqref{system} is fixed throughout.

For a center $x\in\R$ and $0<\eps<\pi/2$, take the upper circular arc
\[
 z=x+r\ee^{\ii\theta},\qquad \eps\le\theta\le\pi-\eps ,
 \qquad z_\pm=x\pm r\cos\eps+\ii r\sin\eps .
\]
Write $T_x(r)$ for the transport from $z_+$ to $z_-$ with initial
matrix $I_m$. The angle $\eps$ will depend continuously on $r$.
The last diagonal entry $U_x(r)=(T_x(r))_{mm}$ has a canonical continuous
phase
\[
 \Phi_x(r)=\im\int_{z_+}^{z_-}\frac{\K_{mm}(z)}{2\pi\ii}\,\dd z,
 \qquad U_x(r)=|U_x(r)|\ee^{\ii\Phi_x(r)} .
\]
This choice retains the number of turns. Path independence in $\HH$
also permits integration along the horizontal chord.

Let $g$ be positive and continuous for small $r>0$. Assume that
\begin{equation}\label{g}
 g(r)\longrightarrow\infty,\qquad g(r)=O(r^{-\alpha})
 \quad(0<\alpha<s/2),\qquad
 \frac{g(r')}{g(r)}\longrightarrow1
 \quad\text{if }r\downarrow0,\ r'/r\longrightarrow1.
\end{equation}
For $\kappa>0$ put $\eps=\exp(-\kappa g(r))$.
For irrational $x$ and $\sigma\in\{+1,-1\}$ define
\[
 L_\sigma(x)=
 \limsup_{\substack{t\in\Q,\ t\to x\\ \sigma(t-x)>0}}w_tg(|t-x|).
\]
We write $+$ for the right and $-$ for the left.

\begin{theorem}\label{phase}
For rational $x$, $T_x(r)\to\exp(N_x/2)$.
For irrational $x$, $|U_x(r)|\to1$ and
\begin{equation}\label{law}
 \limsup_{r\downarrow0}\Phi_x(r)=\frac{\kappa}{2\pi}L_+(x),
 \qquad
 \liminf_{r\downarrow0}\Phi_x(r)=-\frac{\kappa}{2\pi}L_-(x).
\end{equation}
The following three conditions are equivalent at such an $x$.
\begin{enumerate}
\item $T_x(r)\to I_m$.
\item $U_x(r)$ has a limit.
\item $L_-(x)=L_+(x)=0$.
\end{enumerate}
The cluster set of $U_x$ is
\[
 \left\{\ee^{\ii u}: u\in\R,\quad
 -\kappa L_-(x)/(2\pi)\le u\le\kappa L_+(x)/(2\pi)\right\}.
\]
\end{theorem}

The examples $g(r)=\log(1/r)$ and $g(r)=r^{-\alpha}$ give polynomial
and exponentially small endpoint angles. In the first example the
test compares the mass at a rational point with the logarithm of the
reciprocal approximation error. Any finite irrationality exponent
forces convergence. In the second example even a power-law approximation
error can produce a nonzero phase.

\begin{theorem}\label{realization}
For either of these two choices of $g$ and any
$\Lambda_-,\Lambda_+\in[0,\infty]$, every open interval contains
uncountably many irrational $x$ with $L_\pm(x)=\Lambda_\pm$.
For $g(r)=\log(1/r)$ these $x$ can be chosen Liouville.
For $g(r)=r^{-\alpha}$, $0<\alpha<s/2$, they can be chosen of
irrationality exponent $s/\alpha$ if either target is positive, and
of exponent $2$ if both vanish.
\end{theorem}

Dense atomic measures and their local dimensions have been studied
by Falconer~\cite{Fal} and Barral and Seuret~\cite[\S5.1]{BS}.
For related half-plane functions, Lee, Marmi, Petrykiewicz and
Schindler~\cite{LMPS} obtain rational jumps of size $\pi/d^k$
in the real part of the complex $k$-Brjuno function.
The quantity in \eqref{law} measures the difference of boundary
potentials at two moving endpoints. Its dependence on a single
nearby rational at each scale leads to separate one-sided limsups.
No summability over a sequence of best approximations is required.

The scalar test decides convergence. The matrix limits also depend
on how the normalized masses vary as their denominators increase.
Theorem~\ref{unbounded} describes all such limits by segments of
one-parameter groups, using a recurrence argument when the parameters
are unbounded. Proposition~\ref{torus} shows how small eigenvalues
can still generate independent limiting phases.

\section{Reduction to one rational mass}\label{reduction}

Fix $\eta>0$ so small that $u=s-\eta>\max(2,2\alpha)$.
Take $R=R(r)\to0$ with $r=o(R)$ and put $Q=1/(2\sqrt R)$.
In $|t-x|<R$ there is at most one reduced rational $t_*$ of denominator
less than $Q$, since two such rationals have distance greater than
$4R$. Use $N_*=N_{t_*}$ if it exists. Every expression involving
the contribution of a missing $t_*$ will mean zero. Let $\Log$
denote the logarithm in $\HH$ with argument in $(0,\pi)$.

\begin{proposition}\label{atom}
Put
\[
 E_r=\frac rR+R^{u/2}(1+|\log\eps|),\qquad
 H_r(z)=N_*\frac{\Log(z-t_*)-\Log(z_+-t_*)}{2\pi\ii}.
\]
If $E_r\to0$, then uniformly up to any point $z$ of the arc the
transport from $z_+$ to $z$ is
\[
 \exp H_r(z)+O(E_r).
\]
Moreover, with the same choice of $t_*$,
\begin{equation}\label{scalar}
 \int_{z_+}^{z_-}\frac{\K_{mm}(z)}{2\pi\ii}\,\dd z
   =(H_r(z_-))_{mm}+O(E_r).
\end{equation}
The estimates are uniform for $x$ in compact sets.
\end{proposition}

\begin{proof}
The rationals of denominator in $[D,2D)$ are spaced by at least
$1/(4D^2)$. Hence the sum of the norms of the unselected masses
in $|t-x|<R$ is at most
\[
 C_1\sum_{j\ge0}(1+8R D_j^2)D_j^{-u}
 \ll Q^{-u}+RQ^{2-u}\ll R^{u/2},
 \qquad D_j=2^j Q .
\]
For each mass,
\[
 \int_{\rm arc}\frac{|\dd z|}{|z-t|}
 \le\int_\eps^{\pi-\eps}\frac{\dd\theta}{\sin\theta}
 =2\log\cot(\eps/2).
\]
Within distance one of $x$, the masses at distance at least $R$
contribute $O(r/R)$ to the absolute integral. The compensation
for all masses within distance one costs $O(r)$. At distance
greater than one the combined kernel is $O_x((1+t^2)^{-1})$,
so that this part and the constant matrix cost $O_x(r)$. Thus
\begin{equation}\label{error}
 \int_{\rm arc}\left\|\K(z)-\frac{N_*}{z-t_*}\right\|\,|\dd z|
 \ll E_r .
\end{equation}
In particular this proves \eqref{scalar} for the unwrapped integral.

The single-mass flow $F(z)=\exp H_r(z)$ and its inverse are uniformly
bounded. Indeed the scalar factor multiplying $N_*$ has real part
of modulus at most $1/2$, the eigenvalues are real and locally bounded,
and the diagonalizing matrices have bounded condition numbers.
Writing the full flow as $F(z)V(z)$ gives
\[
 V'(z)=\frac1{2\pi\ii}F(z)^{-1}
       \left(\K(z)-\frac{N_*}{z-t_*}\right)F(z)V(z).
\]
The integral equation with $V(z_+)=I_m$ gives
$\|V-I_m\|\le \exp(O(E_r))-1$ with a nonnegative bound in the
exponent. This proves the assertion with the stated multiplication
order.
\end{proof}

In particular $R=r^\gamma$ works whenever $2\alpha/u<\gamma<1$.
For $\eps=r^\kappa$ we may take $R=\sqrt r$, with error
$O(\sqrt r+r^{(s-\eta)/4}|\log r|)$.

\section{One-sided limits and matrix cluster sets}

\begin{proof}[Proof of Theorem~\ref{phase}]
Use $R=r^\gamma$ as above. At rational $x$ the mass selected for all
small $r$ is $N_x$, and the logarithmic difference is
$\ii(\pi-2\eps)$. At irrational $x$ the selected denominator tends
to infinity whenever a selection is made. In particular $w_*=w_{t_*}$
tends to zero. The real part of \eqref{scalar} tends to zero, and
\begin{equation}\label{logratio}
 \Phi_x(r)=\frac{w_*}{2\pi}\log
  \frac{|z_--t_*|}{|z_+-t_*|}+o(1).
\end{equation}
The sign of the logarithm is $\sgn(t_*-x)$.
Writing $\delta=|t_*-x|$, its absolute value is
\[
 B(r,\delta)=\frac12\log
 \frac{(r+\delta)^2-2r\delta(1-\cos\eps)}
      {(r-\delta)^2+2r\delta(1-\cos\eps)} .
\]
This is bounded whenever $|\delta/r-1|$ is bounded away from zero.
It is maximal at $\delta=r$, with value
$\log\cot(\eps/2)=\kappa g(r)+O(1)$. Thus on any sequence with
phase bounded away from zero, $\delta/r\to1$. By \eqref{g} we get
the upper bound for the positive excursions in \eqref{law} and the
corresponding bound for the negative ones.

Conversely, consider any sequence $t=p/d\to x$ from a fixed side
on which $w_tg(\delta)\ge c>0$, now with $\delta=|t-x|$.
By \eqref{bounds} and \eqref{g},
\[
 d\ll \delta^{-\alpha/u}=o(\delta^{-\gamma/2}).
\]
At every radius in $[\delta,2\delta]$ the mass at $t$ is therefore
selected for all sufficiently late terms. At $r=\delta$ the signed
excursion is $\kappa w_tg(\delta)/(2\pi)+o(1)$ in the direction of
that side. At $r=2\delta$ the phase tends to zero. If no such sequence
exists on either side, \eqref{logratio} tends to zero. This proves
both equalities and shows that zero is always a phase cluster value.

If both limsups vanish, \eqref{bounds} and \eqref{logratio} imply
$\|H_r(z_-)\|\to0$. Proposition~\ref{atom} gives matrix convergence.
Continuity of $\Phi_x$ on each sufficiently small punctured interval
supplies every finite intermediate cluster value in \eqref{law}.
For bounded phases the interval is closed, and for an unbounded end
its exponential covers the entire circle. Since $|U_x|\to1$, these
are precisely the stated cluster sets. Any nonzero excursion prevents
convergence of $U_x$.
\end{proof}

Different atoms can have different eigendirections. The following
description keeps these directions in the limit. For each side $\sigma$
let $\mathcal E_\sigma$ consist of all limits
\[
 (h,A)=\lim_{t\to x^\sigma}
 \left(w_tg(|t-x|),\,N_t/w_t\right)
\]
along sequences of rationals from that side. Here $x$ is irrational
and both $L_\sigma$ are finite.

\begin{corollary}\label{matrix}
Under these assumptions the matrix cluster set is
\[
 \cl(T_x)=
 \bigcup_{\sigma=\pm1}\ \bigcup_{(h,A)\in\mathcal E_\sigma}
 \left\{\exp\left(\frac{\sigma\kappa y}{2\pi\ii}A\right):0\le y\le h\right\}.
\]
\end{corollary}

\begin{proof}
The normalized matrices are bounded by \eqref{bounds}. Along a
sequence of transports tending to a matrix other than $I_m$, the
quantity $w_*B(r,\delta)$ stays away from zero by
Proposition~\ref{atom}. Pass to a subsequence of fixed side on which
the displayed pair converges. Since $\delta/r\to1$, a further
subsequence gives $w_*B(r,\delta)/\kappa\to y\in[0,h]$.
The argument difference contributes $O(w_*)$ to the matrix exponent.
This proves inclusion in the displayed union. Conversely, for a
sequence realizing $(h,A)$ with $h>0$, the same mass controls the
whole interval $[\delta,2\delta]$. There $w_t B(r,\delta)/\kappa$
takes endpoint values tending to $h$ and zero. Continuity gives
all required limits. The identity is attained also when both
one-sided limsups vanish.
\end{proof}

\subsection{Matrix limits without a bound on the phase}

For each rational $t$ near an irrational $x$ write
\[
 \delta=|t-x|,\quad \sigma_t=\sgn(t-x),\quad
 M_t=N_t/w_t,\quad h_t=w_t g(\delta),\quad
 F_t(y)=\exp\left(\frac{\sigma_t\kappa y}{2\pi\ii}M_t\right).
\]
Both $F_t(y)$ and its inverse are uniformly bounded for all real $y$,
by real diagonalization with uniformly bounded condition number.
Since $\|M_t\|$ is bounded, differentiation gives a uniform Lipschitz
bound in $y$ as well.

\begin{theorem}\label{unbounded}
Under the hypotheses of Theorem~\ref{phase}, for any irrational $x$
and sufficiently small $\rho_0>0$,
\[
 \cl(T_x)=\bigcap_{0<\rho<\rho_0}
 \overline{\bigcup_{\substack{t\in\Q\\0<|t-x|<\rho}}
                 \{F_t(y):0\le y\le h_t\}} .
\]
This holds also when either one-sided limsup is infinite.
\end{theorem}
\begin{proof}
The right side consists of limits of $F_{t_j}(y_j)$ with $t_j\to x$
and $0\le y_j\le h_{t_j}$. The identity belongs to both sides.
Indeed zero is a cluster value of the unwrapped phase, and along any
sequence of radii tending to zero with phase tending to zero,
\eqref{logratio} and $\|N_*\|\ll w_*$ imply $T_x(r)\to I_m$.

Take a sequence of radii tending to zero on which the transports tend
to a matrix different from $I_m$. As in Corollary~\ref{matrix}, the
selected rational $t=t_*$ exists eventually, $\delta/r\to1$, and
\[
 T_x(r)=F_t(y)+o(1),\qquad
 y=w_tB(r,\delta)/\kappa\le (1+o(1))h_t.
\]
Here the argument difference contributes $O(w_t)$ to the exponent
and commutes with the log-modulus term. The upper bound uses
\eqref{g} and $B(r,\delta)\le\kappa g(r)+O(1)$.

If $y>h_t$ along a subsequence, set $\Delta=y-h_t$ there and
$M=\lfloor y/\Delta\rfloor$. Then $M\to\infty$. Among
$F_t(k\Delta)$, $0\le k\le M$, there are two terms with distinct
indices whose distance tends to zero. Indeed all terms belong to a
fixed bounded subset of a finite-dimensional space, which has a
finite cover by balls of any prescribed positive radius. Multiplying
by the uniformly bounded inverse of the term with smaller index
gives $\|F_t(j\Delta)-I_m\|\to0$ for some $1\le j\le M$ depending
on the radius. Now $y'=y-j\Delta$ lies in $[0,h_t]$ and
$F_t(y')-F_t(y)\to0$. This proves the first inclusion even if the
absolute excess $y-h_t$ is unbounded.

Conversely, suppose $F_t(y_t)$ tends to a matrix other than $I_m$
along a sequence $t\to x$, $0\le y_t\le h_t$. The uniform Lipschitz
bound gives $h_t\ge y_t\ge c>0$ eventually. The selection argument
in the proof of Theorem~\ref{phase} applies throughout
$[\delta,2\delta]$. On this interval the continuous function
$r\mapsto w_tB(r,\delta)/\kappa$ has endpoint values
$h_t+O(w_t)$ and $O(w_t)$. It therefore comes within $O(w_t)$ of
$y_t$. At such a radius Proposition~\ref{atom} and the Lipschitz
bound give $T_x(r)=F_t(y_t)+o(1)$, as required.
\end{proof}

\section{An arithmetic connection}\label{arith}

Let $\tau(n)$ count the positive divisors of $n$ and set
$\beta(n)=\tau(|n|)-2$ for $|n|\ge2$, with $\beta(0)=\beta(\pm1)=0$.
This counts factorizations of $|n|$ into two ordered factors exceeding
one. Define
\begin{align*}
 B(z)&=\sum_{n\ge2}\beta(n)\left(\frac1{z-n}+\frac1{z+n}\right),
 &A(z)&=\frac{\pi}{840}\cot\frac{\pi(z-1)}{840},\\
 K(z)&=\begin{pmatrix}
 0&A(z)&0\\
 0&-B(z-4)&B(z)\\
 0&0&-B(z-4)-B(z+4)
 \end{pmatrix},
 &\K_s(z)&=\sum_{q\ge1}q^{1-s}K(qz+4).
\end{align*}
The paired series for $B$ converges normally off the integers since
$\sum_{n\ge2}\beta(n)/n^2=(\zeta(2)-1)^2$. The residue of $K(z+4)$
at $n$ is
\[
 R_n=\begin{pmatrix}
 0&\mathbf 1_{n\equiv-3\bmod 840}&0\\
 0&-\beta(n)&\beta(n+4)\\
 0&0&-\beta(n)-\beta(n+8)
 \end{pmatrix}.
\]
In particular these initial residues are integral. The shifts $4$ and $8$ make both diagonal gaps positive after
summation at each nonzero rational and allow comparison of the
off-diagonal weight with the second gap by doubling. The modulus
$840$ selects an integral residue class in the first row. Only its
absence at zero and its occurrence at a positive index are needed
for the argument below.

\begin{proposition}\label{example}
The function $\K_s$ has the form \eqref{system} with
$C=\re\K_s(\ii)$ entrywise, and
\begin{equation}\label{mass}
 N_{p/d}=d^{-s}\sum_{k\ge1} k^{-s}R_{kp}
 \qquad ((p,d)=1,\ d>0).
\end{equation}
Its masses satisfy all the hypotheses of Theorems~\ref{phase}
and~\ref{realization}. In particular $[N_1,N_0]\ne0$.
\end{proposition}

\begin{proof}
For every $\eta>0$ one has $\tau(n)\ll_\eta n^\eta$.
Indeed $j+1\le 2^j\le p^{\eta j}$ for all sufficiently large primes,
and the finitely many remaining primes require only fixed factors.
Take $0<\eta<\min(1,s-2)$. Uniformly on compact subsets of $\HH$,
$K(qz+4)=O(q^\eta)$. For the $B$ entries, the terms with
$n\le C_2 q$ have denominators of modulus at least $q\im z$, while
the paired kernel beyond a sufficiently large $C_2 q$ is $O(q/n^2)$.
The cotangent is bounded there. This proves normal convergence.

For each $q$, the difference of the values of $qK(qz+4)$ at $z$
and $\ii$ is
\[
 \sum_{n\in\Z}R_n\left(\frac1{z-n/q}-\frac1{\ii-n/q}\right).
\]
It follows directly by subtraction of the paired fractions and the
partial fractions of the cotangent. At $\ii$ the imaginary part
equals $-\sum_n R_n/(1+(n/q)^2)$ by absolute convergence of the
imaginary parts. Also
\[
 \sum_{q\ge1}q^{-s}\sum_n\frac{\|R_n\|}{1+(n/q)^2}
 \ll\sum_{q\ge1}q^{1+\eta-s}<\infty .
\]
Thus summing the compensated kernels and collecting coincident
rationals gives \eqref{mass} and the required real constant.

Write
\[
 N_t=\begin{pmatrix}0&A_t&0\\0&-a_t&b_t\\0&0&-a_t-c_t\end{pmatrix},
 \qquad w_t=a_t+c_t.
\]
For $p\ne0$, the terms $k=4,16$ give
$a_t\ge4^{-s}d^{-s}$ and $c_t\ge16^{-s}d^{-s}$, respectively.
Indeed $4p$ and $16p+8$ are even of absolute value at least four.
We have $A_t\le\zeta(s)d^{-s}$ and $b_t\le2^s c_t$,
the latter by $\beta(n)\le\beta(2n)$ and the even indices in the
sum for $c_t$. On bounded intervals $|p|\ll d$, so the divisor
bound in \eqref{mass} proves the remaining estimates in \eqref{bounds}.
Suppressing the subscript $t$, direct multiplication gives
\[
 P=\begin{pmatrix}
 1&-A/a&Ab/(c(a+c))\\0&1&-b/c\\0&0&1
 \end{pmatrix},
 \qquad N_tP=P\diag(0,-a,-a-c).
\]
The bounds just proved control $P$ and $P^{-1}$ uniformly.
At $t=0$ one has $A=a=0$, $b=\zeta(s)$ and $c=2\zeta(s)$.
Use the same $P$ with both off-diagonal entries in its first row
set to zero. Finally $[N_1,N_0]_{13}=A_1\zeta(s)>0$ since the
index $k=837$ contributes to $A_1$.
\end{proof}

The arithmetic data can also be recovered from the coefficient on
the open half-plane. If $\mu$ is the M\"obius function, then
\[
 K(z+4)=\sum_{l\ge1}\mu(l)l^{1-s}\K_s(lz).
\]
Indeed the estimate on $K(qz+4)$ gives absolute convergence of
the double series, and the coefficient at scale $n$ contains
$\sum_{l\mid n}\mu(l)$. This inversion acts on the coefficients.
The commutator in Proposition~\ref{example} explains why the
transport estimate uses a conjugated error equation.

\section{Prescribing the two sides}\label{prescribe}

We give the elementary approximation facts used in the construction.
Write $x=[a_0;a_1,a_2,\ldots]$ and denote the convergents by
$p_n/q_n$. Starting with $(p_{-1},q_{-1})=(1,0)$ and
$(p_0,q_0)=(a_0,1)$, each pair is $a_n$ times the preceding
pair plus the pair before that. Consecutive determinants alternate
between $1$ and $-1$. Substitution of the complete quotient
$\xi_{n+1}=[a_{n+1};a_{n+2},\ldots]$ gives
\begin{equation}\label{approx}
 x-\frac{p_n}{q_n}=
 \frac{(-1)^n}{q_n^2(a_{n+1}+\theta_n)},\qquad
 \theta_n=\xi_{n+1}-a_{n+1}+\frac{q_{n-1}}{q_n}\in(0,2).
\end{equation}
Every reduced $p/d$ with $d>1$ and $|x-p/d|<1/(2d^2)$ is a
convergent. To see this, use the two finite continued fractions
for $p/d$, obtained by splitting the last partial quotient
$a\ge2$ into $a-1,1$. For either expansion vary the next complete
quotient over $(1,\infty)$. The resulting interval goes from $p/d$
to its mediant with the preceding convergent. If that convergent
has denominator $b<d$, the interval length is $1/(d(d+b))$.
The two intervals lie on opposite sides by the determinant signs,
and every irrational in either interval has the required prefix.
This proves the assertion.

\begin{proof}[Proof of Theorem~\ref{realization}]
Choose a finite continued fraction prefix whose entire cylinder lies
in the given interval, extending it to $n\ge1$ and $q_n\ge2$.
Such cylinders shrink to any chosen irrational
there by \eqref{approx}. At each subsequent stage let $q=q_n$,
$w=w_{p_n/q_n}$, and let $\lambda$ denote the target on the side of
$p_n/q_n$. This side is determined by the parity of $n$.
For nonconvergents the weighted expression tends to zero, since
\eqref{bounds} bounds it by $O(d^{-u}\log d)$ in the logarithmic
case and by $O(d^{-u+2\alpha})$ in the power case, with $u>2\alpha$.
It suffices to set the targets along the convergents.

For $g(r)=\log(1/r)$ choose $a_{n+1}$ equal to the ceiling of the
following quantity or that ceiling plus one,
\[
 \begin{cases}
 q^n,&\lambda=0,\\
 \max\{q^n,q^{-2}\exp(\lambda/w)\},&0<\lambda<\infty,\\
 \exp(q^{s+1}),&\lambda=\infty .
 \end{cases}
\]
The recurrence implies $n=O(\log q)$, since $q_{n+2}\ge2q_n$.
Consequently $w(n+2)\log q\to0$. For a finite positive target
the exponential term eventually dominates, and \eqref{approx} gives
$w\log(1/|x-p_n/q_n|)=\lambda+o(1)$. For zero the same expression
tends to zero, and for infinity it diverges by $w\gg q^{-s}$.
The bound $a_{n+1}\ge q^n$ for all sufficiently large $n$ gives
a Liouville number.

For $g(r)=r^{-\alpha}$ choose $a_{n+1}=1$ or $2$ at a zero target.
For a positive target put $\lambda_n=\lambda$ if finite and
$\lambda_n=n$ otherwise. Choose either the ceiling of
\[
 B_n=q^{-2}(\lambda_n/w)^{1/\alpha}
\]
or that ceiling plus one. The bounds \eqref{bounds} imply
$w=q^{-s+o(1)}$, so $B_n=q^{s/\alpha-2+o(1)}\to\infty$.
By \eqref{approx} the weighted expression is
$\lambda_n(1+O(1/B_n))$ at positive targets and is $o(1)$ at
zero targets. The irrationality exponent is the limsup of
$\log(1/|x-p/d|)/\log d$ over reduced approximants. Formula
\eqref{approx} gives the asserted values, since nonconvergents
contribute at most $2$ to the limsup. Both constructions leave
two distinct choices at each sufficiently late step. Infinite
regular continued fractions of irrationals are unique, proving
uncountability.
\end{proof}

For example, in the logarithmic case take $\Lambda_-=0$ and
$\Lambda_+=\pi^2/\kappa$. The last diagonal entry has precisely
the first closed quadrant of the unit circle as cluster set.
Changing the right target to infinity gives the whole circle.
Taking both targets zero gives convergence of the full matrix at
a Liouville point.

\begin{corollary}\label{threshold}
In the logarithmic case fix a side $\sigma$ and put
\[
 \chi_\sigma(x)=
 \limsup_{\substack{p/d\to x^\sigma\\(p,d)=1}}
 \frac{\log\log(1/|x-p/d|)}{\log d}.
\]
Then $L_\sigma=0$ for $\chi_\sigma<s$ and $L_\sigma=\infty$ for
$\chi_\sigma>s$. In the power case the corresponding threshold
for the one-sided irrationality exponent is $s/\alpha$.
\end{corollary}
\begin{proof}
Below either threshold the function $g(|x-p/d|)$ is eventually
bounded by $d^{s-2\eta}$ for some small $\eta>0$. Above it,
$g(|x-p/d|)>d^{s+\eta}$ infinitely often on that side.
Apply the upper and lower bounds in \eqref{bounds}, respectively.
\end{proof}

For both choices of angle every finite positive target is therefore
a critical case. The mass $w_t$ enters the critical test itself,
so replacing it by its denominator exponent loses the value of
the limiting excursion. The estimate used here requires
$\alpha<s/2$ in the power case. At the endpoint $\alpha=s/2$
the contribution of unselected denominators in \eqref{error} need
no longer be small by this argument.

\begin{corollary}\label{size}
Let $E$ be the set of real centers where the full transport fails
to converge. For every $g$ in \eqref{g}, $E$ contains a dense
$G_\delta$ on which the cluster set of the last entry is the whole
circle. For $g(r)=\log(1/r)$ the Hausdorff dimension of $E$ is zero.
For $g(r)=r^{-\alpha}$ it is $2\alpha/s$.
\end{corollary}

\begin{proof}
For each positive integer $j$ and side $\sigma$, take the union over
$t\in\Q$ of the open sets of $x$ satisfying
$0<\sigma(t-x)<1/j$ and $w_tg(|t-x|)>j$, restricting to the domain
of $g$. Each union is dense since $g$ tends to infinity.
Intersecting them all and removing the rationals gives the first
claim by Baire's theorem and Theorem~\ref{phase}.

Write $\mu(x)$ for the irrationality exponent. The logarithmic case
requires $\mu(x)=\infty$ for divergence, by Corollary~\ref{threshold}.
In the power case, for every $v>s/\alpha$ the inclusions
\[
 \{x\notin\Q:\mu(x)\ge v\}\subset E\subset
 \{x\notin\Q:\mu(x)\ge s/\alpha\}
\]
hold since $\mu(x)$ is the larger of its one-sided versions.
The Jarn\'ik--Besicovitch theorem \cite{Jar,Bes} gives dimension
$2/b$ for the irrational points with $\mu(x)\ge b$, $b>2$.
Letting $b$ tend to infinity in the first case and $v$ decrease
to $s/\alpha$ in the second proves the assertions.
\end{proof}

\subsection{A full torus of matrix limits}

For unbounded excursions, replacing $M_t$ by its limit before
exponentiating can lose entire coordinates. The following family
uses the general system \eqref{system}, separately from the divisor
example of Section~\ref{arith}.

\begin{proposition}\label{torus}
For every $m\ge2$ there is a system of size $m$ with noncommuting
masses and an irrational center $x$ for which $M_t$ has a rank-one
limit as $t\to x$, yet
\[
 \cl(T_x)=\{\diag(u_1,\ldots,u_m): |u_j|=1\ (1\le j\le m)\}.
\]
\end{proposition}
\begin{proof}
Take $s=3$, $g(r)=1/r$, $\kappa=2\pi$ and $C=0$. With $E_{1m}$
the elementary matrix, for $t=p/q$ reduced set
\[
 P_q=I_m+q^{-1}E_{1m},\quad
 D_q=-\diag(q^{1-m},q^{2-m},\ldots,1),\quad
 N_t=q^{-3}P_q D_qP_q^{-1}.
\]
The bounds follow from $w_t=q^{-3}$ and $P_q^{-1}=I_m-q^{-1}E_{1m}$.
In each unit interval there are at most $q+1$ such points of
denominator $q$, so summing $O(q^{-2})$ and then applying the
weight $(1+t^2)^{-1}$ gives the required integrability.
With $b_q=q^{1-m}$ the $(1,m)$ entry of $[N_{1/2},N_{1/3}]$ is
$2^{-3}3^{-3}(1-b_2)(1-b_3)(1/2-1/3)>0$.
At any irrational center $q\to\infty$, and $M_t\to-\diag(0,\ldots,0,1)$.
Also $P_q\to I_m$, so every limit in Theorem~\ref{unbounded}
is diagonal unitary.

Choose $x=[0;2,a_2,\ldots]$ with $a_{n+1}=q_n^{m+1}$ for $n\ge1$.
At its convergents $t=p_n/q_n$ with $q=q_n$, \eqref{approx} gives
$h_t=q^m+\theta_n/q$. Both one-sided limsups are infinite.
On the right side $F_t(y)$ is conjugate by $P_q$ to
\[
 \diag(\ee^{\ii y/q^{m-1}},\ldots,\ee^{\ii y/q},\ee^{\ii y}).
\]
Fix any target on the diagonal torus. Start with $0\le y<2\pi$
giving the last coordinate exactly. At step $j=1,\ldots,m-1$ add
$2\pi q^{j-1}k_j$ with $0\le k_j<q$ integral. This preserves the
last $j$ coordinates and gives $q$ equally spaced choices for the
next one. Choose the nearest, with angular error at most $\pi/q$.
The final $y$ is less than $2\pi q^{m-1}$, hence less than $h_t$
for all sufficiently large $q$. As $q\to\infty$ through these
convergents, $F_t(y)$ tends to the target. Theorem~\ref{unbounded}
gives the reverse inclusion.
\end{proof}

For $m=2$, taking $y=0$ and $y=2\pi\lfloor q/2\rfloor$ gives limits
$I_2$ and $\diag(-1,1)$, respectively. The last diagonal entry
tends to $1$ in both cases. Thus that entry detects convergence at
a center, but its subsequential limit need not determine the limiting
matrix.

\paragraph{Finite checks.}
The script \texttt{anc/check.py} verifies 185 diagonalizations for
finite sums in \eqref{mass} by rational arithmetic. It also compares
the transport along an arc and a chord for a three-mass truncation
at $s=4$ and tests the signs in \eqref{logratio}. These finite
calculations are independent of the estimates for the infinite system.
The second script \texttt{anc/check\_torus.py} uses rational
arithmetic in turns to check the commutators and the choices of phases
in Proposition~\ref{torus} for sizes two through six. Both outputs
are included in \texttt{anc/}.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on the boundary behavior of matrix transport for divisor kernels as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with mathematical arguments, finite checks and preparation of the English manuscript. This included extending the matrix cluster set formula to unbounded phases and constructing the diagonal torus example. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}